\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=23mm,top=24mm,bottom=25mm,headheight=15pt,headsep=11pt,footskip=24pt]{geometry}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,tikz,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{142F44}
\definecolor{sea}{HTML}{006C68}
\definecolor{slate}{HTML}{485D6E}
\hypersetup{colorlinks=true,citecolor=sea,linkcolor=sea,urlcolor=sea,
pdftitle={Exact Bell-pair requirements for a four-party parity state},pdfauthor={Jiankun Su}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\parity}{\ket{P_G}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\topic}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Exact Bell-pair requirements for a\\[3pt]four-party parity state}\\[9pt]
{\large Jiankun Su}\\[3pt]
{\small Independent researcher, Kunming, China}\\[4pt]
{\small 26 December 2026}
\end{center}
\begin{abstract}
Four laboratories share a fixed integer number of maximally entangled pairs of dimension $q$ on each link. For a finite abelian group $G$ of order $q$, three laboratories are to hold the labels $b,c,b+c$ in coherent superposition and the fourth a copy of $(b,c)$. We determine the exact number of copies obtainable by local operations and classical communication. Seven bipartitions and three tripartitions give necessary and sufficient conditions, both for state preparation and for the corresponding distributed encoder. An integer shortfall in any test forces a fidelity gap even for trace-preserving separable channels. We decompose every feasible stock into blocks for one or two copies and unused pairs. Local changes of basis on a triangle, followed by a phase correction at the fourth laboratory, realize the two-copy blocks. For arbitrary nonnegative link prices we derive the exact cost at every block length. Joint preparation can save up to one eighth of the cost of preparing copies separately, and this bound is sharp.
\end{abstract}

\section{A finite allocation problem}

Given a fixed stock of entangled pairs on a network, how many copies of a specified pure state can the laboratories prepare? On a tree, the Schmidt ranks across the edge cuts determine the exact resource requirements \cite{YSM}. Cycles allow several ways to meet a demand. Even when every cut has enough capacity, it may be impossible to satisfy all demands simultaneously. We solve this allocation problem for a family of four-party states.

Let $G$ be a finite abelian group in additive notation, $q=|G|\ge2$. The laboratories are $A,B,C,D$. The target is
\begin{equation}\label{eq:state}
\parity=\frac1q\sum_{b,c\in G}
\ket{b,c}_A\ket b_B\ket c_C\ket{b+c}_D .
\end{equation}
The letters $B,C,D$ name the three leaves and $A$ the center, irrespective of the supply graph. The term parity refers to addition in $G$. Each leaf holds a uniform symbol, any two leaf symbols determine all the labels, and the center has a coherent copy of both independent symbols.

Two obstructions arise even in this small network. First, a tripartition can detect a shortage missed by every bipartition. Second, a stock that suffices for two copies need not split into two feasible single-copy stocks. We prove that ten tests capture the entire obstruction to preparation and that blocks of at most two copies always suffice. At suitable prices a single copy costs four units and two copies together cost seven. Section~\ref{sec:cost} proves that this one-eighth saving is optimal.

\topic{Relation to earlier cost bounds}
Partition bounds arise in GHZ distillation and common key distribution \cite{SE,IRT}. Our converse uses the uniform-support estimate of \cite[Lemma~4]{Su}. That work studied how knowledge of link prices before purchase can reduce the mean bill. It also constructed families of states with different preparation costs that become locally unitarily equivalent whenever any two laboratories merge. Here we fix the target \eqref{eq:state} and specify the integer stock on each of six links. The new steps are the constructive decomposition of all such feasible stocks, the classification of the minimal blocks and the resulting cost at every block length.

\topic{The qubit case}
For $G=\mathbb Z_2$, applying a Hadamard gate at each leaf gives the graph state on the path $B,A_1,D,A_2,C$, where $A_1,A_2$ are the two qubits at $A$. Indeed, for leaf bits $s,t,u$ at $B,C,D$ the sign is $(-1)^{bs+ct+(b+c)u}$. This five-qubit stabilizer state belongs to the unique indecomposable five-qubit class on four parties in \cite[Sec.~3.4, Fig.~4]{EK}, up to relabeling. The earlier four-party example of \cite[Sec.~VIII]{BFG} uses six qubits.

One can check indecomposability directly. Each leaf qubit must belong to a single factor in a tensor product decomposition after party-local unitaries. All one-party reductions have full rank, excluding a pure local factor. A nontrivial splitting would therefore leave some leaf $i$ in a factor with only a subsystem of $A$. That subsystem would purify $i$, giving mutual information $I(A:i)=2$ bits. In fact $S(A)=2$, $S(i)=1$ and $S(Ai)=S(jk)=2$ since any two leaves are maximally mixed, so $I(A:i)=1$. For a direct product $G=G_1\times G_2$, regrouping local registers instead gives $\parity=\ket{P_{G_1}}\otimes\ket{P_{G_2}}$. The irreducibility in Section~\ref{sec:classification} concerns resource stocks.

\section{The ten inequalities}

One unit of supply is the state $\Phi_q=q^{-1/2}\sum_{a\in G}\ket{a,a}$ on a specified edge. All input pairs are independent. Each party may process all of its registers jointly, use local ancillas, communicate classically without charge and discard registers. No extra entanglement, postselection, catalyst, outside relay or mid-protocol purchase is allowed. Exact preparation means deterministic output on the target registers. We also consider trace-preserving separable channels (SEP), which contain local operations and classical communication (LOCC) \cite{LOCC}.

Write $L=\{B,C,D\}$. For $\{i,j,k\}=L$ let $x_i$ count pairs on $Ai$ and let $y_i$ count pairs on $jk$, the edge \emph{opposite} $i$. Put
\[
 X=x_B+x_C+x_D,\qquad z_i=y_j+y_k .
\]
Thus $z_i$ counts leaf links incident to $i$, with multiplicity. Stocks are nonnegative integers, and zero stocks are allowed.

\begin{theorem}[Exact finite supply]\label{thm:main}
For an integer $n\ge0$, the following conditions are equivalent.
\begin{enumerate}
\item The stock prepares $\parity^{\otimes n}$ by deterministic LOCC.
\item The stock prepares $\parity^{\otimes n}$ by trace-preserving SEP.
\item The stock satisfies the ten inequalities
\begin{equation}\label{eq:ten}
\boxed{\quad
\begin{aligned}
 X&\ge 2n,\\
 x_i+z_i&\ge n,\\
 X-x_i+z_i&\ge 2n,\\
 X+z_i&\ge 3n
\end{aligned}
\qquad(i\in L).\quad}
\end{equation}
\end{enumerate}
A protocol using blocks of at most two copies suffices. If any test fails, the squared fidelity of every trace-preserving SEP output with the entire target is at most $q^{-1/2}$.
\end{theorem}

In particular, the maximum number of exact copies is $\lfloor T\rfloor$, where
\begin{equation}\label{eq:T}
 T=\min\left\{\frac X2,\ \min_i(x_i+z_i),\
              \min_i\frac{X-x_i+z_i}{2},\ \min_i\frac{X+z_i}{3}\right\}.
\end{equation}
The integrality refers to whole $\Phi_q$ pairs. Only for $q=2$ is one such unit one qubit Bell pair. For other $q$ we do not allow arbitrary budget subdivisions in the finite theorem.

\topic{Distributed encoding}
The same ten tests characterize exact implementation of $V^{\otimes n}$ for the isometry
\[
 V\ket{b,c}_A=\ket b_B\ket c_C\ket{b+c}_D .
\]
The encoder must act coherently on arbitrary inputs, including those entangled with a reference. For necessity, prepare $n$ maximally entangled pairs of local dimension $q^2$ at $A$. Retain one half of each to form a reference of total dimension $q^{2n}$. Applying $V^{\otimes n}$ to the other halves gives
\[
 (I_{\mathrm{ref}}\otimes V^{\otimes n})\Phi_{q^2}^{\otimes n}
   =\parity^{\otimes n},
\]
where the reference takes the role of $A$ in \eqref{eq:state}. Thus Theorem~\ref{thm:main} applies, including its squared-fidelity bound on this input.

For sufficiency, use one copy of \eqref{eq:state} per input for gate teleportation \cite{GC}. At $A$ measure each input register and the corresponding resource register in a generalized Bell basis. Conditional on the outcomes, the byproducts before $V$ are shifts by $s,t\in G$ and phases $\chi(b)\psi(c)$ for known characters. Exchanging their order changes only a global phase, since $\chi(b+s)\psi(c+t)=\chi(s)\psi(t)\chi(b)\psi(c)$. After $V$ the shifts act by $s,t,s+t$ at $B,C,D$ and the phases act at $B,C$. All corrections are local and work coherently across copies. In the terminology of quantum network communication \cite{LOW}, the task has one sender, a prescribed joint output and a fixed initial supply of pairs.

\section{Converse and a shortage invisible to bipartitions}\label{sec:conv}

Let $F$ denote the expectation of the output density operator in the pure target vector. For a partition into $k\ge2$ blocks, let $M$ be the number of crossing $\Phi_q$ pairs. Within each block the parties may now cooperate freely. If the target has equal absolute amplitudes on $J$ distinct product basis strings, with a uniform distribution on $l_i$ symbols at block $i$, the partition estimate gives
\begin{equation}\label{eq:partition}
 F^{k-1}\le q^M J\bigg/\prod_{i=1}^k l_i .
\end{equation}
This is the bound of \cite[Lemma 4]{Su}, based on the branch argument in \cite[Sec.~8]{SE}. We include its short derivation to specify the fidelity convention.

\begin{proof}[Proof of \eqref{eq:partition}]
Absorb internal pairs and local ancillas into the maps, and resolve discarded registers into Kraus branches. Set $N=q^M$. In one product branch with local matrices $K_i$, write $p$ for its probability and $r=N^{-2}\prod_i\|K_i\|_{\rm F}^2$ for its probability on the maximally mixed input. For a target string $s$ let $b_s$ be the modulus of the unnormalized output amplitude. Contracting the Bell indices gives
\[
 b_s\le N^{-1/2}\prod_i\|\bra{s_i}K_i\|_2 .
\]
Indeed, merging two tensors over all common indices costs at most the product of their Frobenius norms by matrix multiplication. Repeating this step contracts the graph. By H\"older's inequality and the $J/l_i$ occurrences of each symbol,
\[
 \left(\sum_s b_s^{2/k}\right)^k
 \le N^{-1}\prod_i\sum_s\|\bra{s_i}K_i\|_2^2
 \le Nr\,J^k\big/\prod_i l_i .
\]
The branch contributes at most $(\sum_s b_s)^2/J$ to $F$. The inequality
\[
 (\textstyle\sum_s b_s)^{2k-2}
 \le (\textstyle\sum_s b_s^{2/k})^k
      (\textstyle\sum_s b_s^2)^{k-2}
\]
and $\sum_s b_s^2\le p$ bound this contribution by
$(NrJ/\prod_i l_i)^{1/(k-1)}p^{(k-2)/(k-1)}$. Omit the last factor for $k=2$. Sum over branches using H\"older and trace preservation on both inputs.
\end{proof}

Across the cuts $A$, $i$ and $Ai$ the Schmidt spectra of \eqref{eq:state} are flat of ranks $q^2,q,q^2$. Indeed the reduced state on any two leaves is maximally mixed because tracing out $A$ removes cross terms and every pair of labels occurs exactly once. The same holds at $A$ since the three-leaf strings are distinct. The three types of cuts have $X,x_i+z_i,X-x_i+z_i$ crossing pairs respectively. Apply \eqref{eq:partition} in Schmidt bases. For $A\mid i\mid jk$ there are $X+z_i$ crossing pairs. Use the displayed basis in \eqref{eq:state}, with $J=q^{2n}$ and block alphabet sizes $q^{2n},q^n,q^{2n}$. Thus for every $i$,
\begin{equation}\label{eq:fidelity}
 F\le \min\left\{1,q^{X-2n},q^{x_i+z_i-n},q^{X-x_i+z_i-2n},
                       q^{(X+z_i-3n)/2}\right\}.
\end{equation}
This proves necessity and the fidelity gap. If $T<n$, choose a term attaining the minimum in \eqref{eq:T}. Its exponent in \eqref{eq:fidelity} is $T-n$ times one of $2,1,2,3/2$, so $F\le q^{T-n}$.

\topic{All bipartitions can pass}
For $x_i=6$ and $y_i=3$ at every leaf, all seven bipartitions permit nine copies. Each tested tripartition has only $24$ crossing pairs, against a demand of $27$. The exact answer is eight. Two direct copies and three two-copy blocks, one block for each choice of omitted spoke, use precisely this stock.

\section{Four preparation protocols}\label{sec:blocks}

We use a pair to teleport one $q$-dimensional register. A demand for a pair along a path can be met by entanglement swapping, using a separate pair on each edge of that path. Distinct demands may share an edge if they use distinct pairs. Write $Ai$ for a spoke. The following descriptions specify all pairs consumed.

\topic{Direct preparation}
Use one pair on each spoke. Prepare \eqref{eq:state} locally at $A$ and teleport the three leaf registers to their destinations.

\topic{Preparation at a leaf}
Use two pairs on $Ai$ and one on each of $ij,ik$. Prepare the state at $i$ and teleport the two center registers and the two other leaf registers.

\topic{A tree on the leaves}
Use one pair on each of two distinct leaf edges and one on each of any two distinct spokes. The middle leaf of the tree prepares
$q^{-1}\sum_{b,c}\ket b\ket c\ket{b+c}$ locally and teleports the two outside registers. The two leaves with spokes each add their symbol into a fresh register initialized to zero and teleport that register to $A$. These are controlled additions in the label basis. The pair of teleported labels is in bijection with $(b,c)$, so a local permutation at $A$ completes the preparation.

\begin{lemma}[Two copies on a triangle]\label{lem:triangle}
One pair on each leaf edge and four spoke pairs suffice for two copies. For each copy choose two distinct spokes, independently of the choice for the other copy. Each occurrence of a spoke consumes one pair.
\end{lemma}

\begin{proof}
Fix an isomorphism of the second copy of $G$ with its character group $\widehat G$. We write the group law on $G\times\widehat G$ as $u+v=(x+y,\chi\psi)$ for $u=(x,\chi)$ and $v=(y,\psi)$. Use the Weyl basis \cite{Knill,Werner}
\[
 U_u\ket t=\chi(t)\ket{t+x},\qquad U_u U_v=\chi(y)U_{u+v},
 \qquad \tr(U_w^\dagger U_u)=q\,\delta_{wu}.
\]
The trace identity follows from character orthogonality and the vanishing trace of a nontrivial shift. Label the pairs on $DB,BC,CD$ by $a,b,c$, respectively. In local register order the input is
\[
 q^{-3/2}\sum_{a,b,c\in G}\ket{a,b}_B\ket{b,c}_C\ket{c,a}_D .
\]
With $(U_u)_{ab}=\bra a U_u\ket b$, the local changes of basis at $B,C,D$ have rows
\[
 q^{-1/2}(U_u)_{ab},\qquad q^{-1/2}(U_v)_{bc},\qquad
 q^{-1/2}(U_w^\dagger)_{ca}.
\]
Each matrix of rows is unitary. Including the normalization of the three pairs, the resulting amplitude at $(u,v,w)$ is
\begin{equation}\label{eq:phase}
 q^{-3}\tr(U_u U_v U_w^\dagger)
       =q^{-2}\chi(y)\,\mathbf 1_{\{w=u+v\}} .
\end{equation}
For each coordinate, the chosen leaves coherently copy their labels and teleport the copies to $A$. Any two of $x,y,x+y$ determine $(x,y)$ by a permutation of the two received registers. Independently, any two of $\chi,\psi,\chi\psi$ determine $(\chi,\psi)$. For example, if the first coordinate omits $B$ and the second omits $C$, the center receives $(y,x+y)$ and $(\chi,\chi\psi)$. After the two permutations, it applies the diagonal unitary
\[
 \ket{x,y,\chi,\psi}_A\ \longmapsto\
 \overline{\chi(y)}\,\ket{x,y,\chi,\psi}_A .
\]
This cancels the phase in \eqref{eq:phase}. Relabeling the character registers by the inverse isomorphism gives the two desired copies.
\end{proof}

For qubits, deleting the phase in \eqref{eq:phase} would leave two three-leaf parity states, each equivalent to a GHZ state by local Hadamards. Bennett et al.\ \cite[Fig.~3]{Bennett} showed that a triangle of three EPR pairs and two GHZ states are incomparable under exact deterministic LOCC. Here the four additional spoke pairs bring the registers needed for the phase correction together at $A$. The three leaves never perform the forbidden conversion.

\section{Integer decomposition}\label{sec:integer}

Call a stock \emph{feasible at $n$} if it satisfies \eqref{eq:ten}. We prove a stronger form of sufficiency. The original stock can be split into disjoint supplies for the protocols of Section~\ref{sec:blocks}, including any pairs used for routing, plus unused pairs. The split is at the level of input pairs, before the protocol begins.

\subsection{More than two spokes per copy on average}

Suppose $n>0$ and $X>2n$. If all $x_i>0$, remove one direct copy. Each $x_i$ falls by one and $X$ falls by three. The first inequality holds at $n-1$ since $X\ge2n+1$, and the other three families lose exactly the amounts by which their right sides decrease.

If $x_i=0$, some $x_k\ge n+1$. Prefer such a $k$ joined to $i$ by a stocked leaf edge. Move one spoke from $k$ to $i$ by swapping along $Aki$. If no such $k$ is adjacent to $i$, let $j$ be the third leaf. Since $z_i\ge n$, edge $ij$ is stocked and $x_j\le n$. Edge $ik$ is empty, and
\[
 z_k\ge 2n-X+x_k=2n-x_j\ge n.
\]
Thus $kj$ is stocked as well. In this case use the path $Akji$.

Either move keeps $X$ fixed, increases $x_i$ by one, decreases $x_k$ by one and reduces both $z_i,z_k$ by one. Check the inequalities in the stock before the move.
\begin{itemize}
\item At $i$, $x_i+z_i$ is unchanged. The other two left sides start at $X+z_i\ge3n+1$ and lose two and one respectively. This suffices since $n\ge1$.
\item The path uses a stocked leaf edge at $k$, so $z_k\ge1$. Hence $x_k+z_k\ge n+2$, and $X+z_k\ge 2n+x_k\ge3n+1$. These lose two and one respectively. The quantity $X-x_k+z_k$ is unchanged.
\item Only on the longer path does $z_j$ decrease, by two. Here $z_j=z_i+z_k\ge3n-x_j\ge2n$. Hence $x_j+z_j\ge3n$, $X-x_j+z_j\ge3n+1$ and $X+z_j\ge4n+1$. All three have the required slack.
\end{itemize}
Each move fills a missing spoke without emptying another. The new spoke has count $1<n+1$, so it cannot serve as the source of a second move. After at most two moves remove one direct copy, assigning the original pairs along each path to that block. The paths may share an edge but consume different pairs. Repeat while $X>2n$ and $n>0$.

\subsection{Exactly two spokes per copy on average}

If $n=0$, stop. At $X=2n$ the remaining tests simplify to
\begin{equation}\label{eq:tight}
 z_i\ge\max\{n,x_i\} \quad(i\in L).
\end{equation}
First suppose $x_i=n+h>n$. Then $1\le h\le n$ and $x_j+x_k=n-h$. We will take $h$ single copies prepared at $i$. They need $2h$ spokes at $i$ and $h$ pairs on each of $ij,ik$. If both edges have enough pairs, remove these blocks. The degrees $z_i,z_j,z_k$ fall by $2h,h,h$, so each remains at least $n-h$, and every remaining spoke count is at most $n-h$.

If the smaller of $ij,ik$, say $ij$, holds only $b<h$ pairs, route $r=h-b$ of its demands via $k$. The initial supplies on $ik$ and $jk$ are at least
\[
 z_i-b\ge n+h-b\ge h+r,\qquad z_j-b\ge n-b\ge r .
\]
The detour leaves the losses at $i,j$ unchanged, while $z_k$ falls by $h+2r$. Since $ij$ carries $b$ pairs, before the detour
\[
 z_k=z_i+z_j-2b\ge (n+h)+n-2b=(n-h)+n+2r\ge n+2r .
\]
The remaining degree at $k$ is therefore at least $n-h$. All remaining spokes have counts at most $n-h$, so \eqref{eq:tight} holds at $n-h$. Each routed demand belongs to its own single-copy block.

\subsection{The remaining pairs of spokes}

Relabel the remaining demand as $n$. We now have $X=2n$, $x_i\le n$ and $z_i\ge n$ for each $i$. List $n$ pairs of distinct spokes by omitting $Ai$ exactly $n-x_i$ times. This works because the omissions sum to $n$. The list accounts for every remaining spoke.
\begin{itemize}
\item While $n\ge2$ and all three leaf edges are stocked, take the first two entries of the list and one pair on each leaf edge. Lemma~\ref{lem:triangle} supplies two copies. Each $z_i$ falls by two, and the shortened list describes exactly the remaining spokes.
\item If $n=1$, at least two distinct leaf edges are stocked since all $z_i\ge1$. Use a tree on the leaves. If $n\ge2$ and an edge is empty, each of the other two holds at least $n$ pairs by the degree bounds at the ends of the empty edge. Use the same leaf tree for every remaining entry.
\end{itemize}
These steps exhaust the list. Together with Section~\ref{sec:conv} they prove Theorem~\ref{thm:main}.\hfill$\square$

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,lab/.style={circle,fill=white,draw=ink,thick,inner sep=2pt,minimum size=6.5mm,font=\small\sffamily}]
\foreach \offset/\case in {0/1,7.5/2}{
\begin{scope}[shift={(\offset,0)}]
\coordinate (A) at (0,1.05);
\coordinate (B) at (0,3.25);
\coordinate (C) at (-2.65,0);
\coordinate (D) at (2.65,0);
\draw[sea,very thick] (B)--node[left=1pt,text=ink] {$1$} (C)
  --node[below,text=ink] {$1$} (D)--node[right=1pt,text=ink] {$1$} (B);
\draw[ink,thick] (A)--node[above,pos=.54,yshift=1.5pt] {$2$} (D);
\ifnum\case=1
\draw[ink,thick] (A)--node[above,pos=.54,yshift=1.5pt] {$2$} (C);
\node[font=\small\sffamily,text=ink] at (0,-.95) {Same omission \quad $(0,2,2)$};
\else
\draw[ink,thick] (A)--node[above,pos=.54,yshift=1.5pt] {$1$} (C);
\draw[ink,thick] (A)--node[right] {$1$} (B);
\node[font=\small\sffamily,text=ink] at (0,-.95) {Different omissions \quad $(1,1,2)$};
\fi
\foreach \p in {A,B,C,D} \node[lab] at (\p) {\p};
\end{scope}}
\end{tikzpicture}
\caption{The two irreducible two-copy supplies, up to relabeling. Each edge label counts pairs. Both copies on the left use $AC,AD$. On the right the first uses $AC,AD$ and the second uses $AB,AD$. Each triangle contains three leaf pairs in total.}
\label{fig:triangle}
\end{figure}

\topic{Why two copies can be necessary}
In both configurations of Figure~\ref{fig:triangle}, $X=4$. A split into two feasible single copies would give each exactly two spokes. By \eqref{eq:tight} each would need a positive degree at all three leaves and hence at least two leaf pairs. The triangle contains only three pairs in total.

\section{Classification of the minimal blocks}\label{sec:classification}

Consider the additive semigroup of feasible tuples $(n;x,y)$, including $n=0$. Call a nonzero tuple \emph{irreducible} if it is not the sum of two nonzero feasible tuples. A surplus pair alone is a tuple of degree zero, where the degree is $n$. In positive degree, irreducibility therefore requires minimality under coordinatewise reduction of the stock.

\begin{proposition}\label{prop:blocks}
The irreducible tuples consist of the six unit surpluses, $25$ single-copy supplies and six two-copy supplies. Up to simultaneous permutation of the three leaf positions in both triples, the positive-degree list is Table~\ref{tab:blocks}.
\end{proposition}

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{cccc l}
\toprule
$n$ & $(x_B,x_C,x_D)$ & $(y_B,y_C,y_D)$ & Orbit size & Construction\\
\midrule
1 & $(0,0,2)$ & $(0,2,1)$ & 6 & Leaf root with a detour\\
1 & $(0,0,2)$ & $(1,1,0)$ & 3 & Leaf root\\
1 & $(0,1,1)$ & $(0,1,1)$ & 3 & Leaf tree rooted at $B$\\
1 & $(0,1,1)$ & $(1,0,1)$ & 6 & Leaf tree rooted at $C$\\
1 & $(0,1,2)$ & $(0,1,0)$ & 6 & Direct with one swap\\
1 & $(1,1,1)$ & $(0,0,0)$ & 1 & Direct\\
\midrule
2 & $(0,2,2)$ & $(1,1,1)$ & 3 & Triangle, same omission\\
2 & $(1,1,2)$ & $(1,1,1)$ & 3 & Triangle, different omissions\\
\bottomrule
\end{tabular}
\caption{Irreducible supplies with positive demand. The leaf columns are in the order $CD,BD,BC$. Orbit sizes count different labeled stocks.}
\label{tab:blocks}
\end{table}

\begin{proof}
The decomposition in Section~\ref{sec:integer} leaves no irreducibles above degree two. At degree two, only the two configurations in Figure~\ref{fig:triangle} can remain. Neither can lose a pair since $X=4$ and every $z_i=2$. The preceding counting argument rules out a split into singles.

For degree one and $X=2$, sort the spokes. If $x=(0,0,2)$, the degrees at $B,C,D$ must be at least $1,1,2$. If $D$ meets both neighbors, one pair on each incident edge suffices. Otherwise two pairs on its only incident edge and one on $BC$ are necessary and sufficient. For $x=(0,1,1)$ every leaf needs degree one, so the minimal choices are precisely the three two-edge trees.

If $X>2$, the extraction of a direct copy uses exactly three original spokes. Thus minimality forces $X=3$. With $(1,1,1)$ no leaf edge is needed. With $(0,0,3)$ the tests at $B,C,D$ imply $z_B,z_C\ge1$ and $z_D\ge2$, so one spoke can be discarded. With $(0,1,2)$, if $BD$ is absent, both $BC$ and $CD$ must be present and the supply contains a tree solution with $(0,1,1)$. Otherwise $BD$ alone suffices. Removing any pair from this last four-pair supply fails a test. Counting the distinct permutations yields the table.
\end{proof}

In particular, the second triangle orbit is indispensable for fixed inventories, even though the two cheapest spokes can always be used twice when minimizing a linear price without capacity bounds.

\section{Exact cost at every block length}\label{sec:cost}

Now allow unlimited purchases on the edges of any connected graph on the four laboratories. Edges outside this graph have zero initial stock and cannot be purchased. Prices are nonnegative and additive per $\Phi_q$ pair. Let $d$ be the shortest-path pseudometric on this graph. Any purchased pair costs at least its $d$-price. Conversely, each demanded pair can be obtained at its $d$-price by swapping along a shortest path, since there are no capacity bounds. Define
\[
\begin{aligned}
 r_i&=d(A,i), & R&=\sum_i r_i, & a&=R-\max_i r_i,\\
 d_{ij}&=d(i,j), & P&=(d_{BC}+d_{BD}+d_{CD})/2, &
 \ell&=\max_{i\ne j\in L} d_{ij}.
\end{aligned}
\]
Write $\tau=2P-\ell$ for the cheapest tree on the leaves and $M=\min_i(2r_i+d_{ij}+d_{ik})$ for the cheapest preparation at a leaf, where $\{i,j,k\}=L$.

\begin{theorem}[Block cost and sharp saving]\label{thm:cost}
Let $C_n$ be the minimum bill for $n$ exact copies, under either LOCC or trace-preserving SEP. Then
\begin{align}
 C_1&=\min\{R,M,a+\tau\}, & K&=\min\{R,M,a+P\},\label{eq:one}\\
 C_n&=2\lfloor n/2\rfloor K+(n\bmod 2)C_1,\qquad & K&=\lim_{n\to\infty} C_n/n.\label{eq:many}
\end{align}
For every price system, $7C_1/8\le K\le C_1$. Both bounds are attained with positive prices. Hence the largest possible saving per copy from joint preparation relative to repeated single copies is $1/8$.
\end{theorem}

\begin{proof}
At shortest-path prices any detour in a single-copy block can be replaced by its direct demand at no greater cost. The three single-copy protocols give respectively $R,M,a+\tau$. The cheapest triangle block uses the two cheapest spokes twice and costs $2a+2P$. Thus the best bill for two copies is $2\min\{C_1,a+P\}=2K$, since $\ell\le P$ implies $P\le\tau$.

For a feasible purchase of cost $W$, let $s,t$ count single- and two-copy blocks in its decomposition. Unused pairs have nonnegative cost. Put $\epsilon=n\bmod 2$. Since $s+2t=n$, $s\ge\epsilon$ and $C_1\ge K$,
\[
 W\ge sC_1+2tK=nK+s(C_1-K)
 \ge nK+\epsilon(C_1-K)
 =2\lfloor n/2\rfloor K+\epsilon C_1 .
\]
Taking $\lfloor n/2\rfloor$ optimal two-copy preparations and, if needed, one optimal single attains the bound. Dividing by $n$ and taking the limit gives \eqref{eq:many}.

For the sharp bound suppose $\delta=C_1-K>0$, so $K=a+P$. Comparing with the tree and direct protocols gives
\[
 \delta\le \tau-P=P-\ell,\qquad \max_i r_i\ge P+\delta .
\]
Since $2P\le3\ell$, we have $P\ge3\delta$. The triangle inequality gives $r_i\ge\max_j r_j-\ell\ge2\delta$ for every $i$. Consequently $K=a+P\ge7\delta$, as claimed. Equal prices on all six edges give $K=C_1$. With leaf prices all one and spokes priced $(1,1,2)$, shortest paths preserve these prices and $C_1=4$, $C_2=7$, giving equality at the other end.
\end{proof}

\topic{Equality at maximal saving}
For $C_1>0$, equality $K=7C_1/8$ forces $P=3\delta$, $a=4\delta$ and $\ell=2\delta$. All three leaf distances must therefore equal $2\delta$. The two smallest spoke distances both equal $2\delta$ and the largest equals $4\delta$ by the lower bound above and the triangle inequality. Thus the extremal shortest-path prices are unique up to scaling and relabeling.

\topic{Two other examples}
Spokes of price two and leaf edges of price one give $(C_1,C_2,C_3,C_4)=(6,11,17,22)$. A strict saving also occurs at planar Euclidean prices. Put $B=(-1/2,0)$, $C=(1/2,0)$, $D=(0,\sqrt3/2)$ and $A=(0,-\sqrt3/2)$. The leaves form a unit equilateral triangle, the spoke prices are $(1,1,\sqrt3)$ and $C_1=2+\sqrt3>7/2=K$.

\section{Rates, scope and reproducibility}

\topic{From integer stocks to rates}
For real edge budgets $s\ge0$ per unit of a scaling parameter, evaluate $T(s)$ by \eqref{eq:T}. With stocks $\lfloor ms\rfloor$ rounded down componentwise, the exact output divided by $m$ tends to $T(s)$ by continuity and homogeneity. Missing edges stay missing. If $n_m/m\ge T(s)+\epsilon$ for $\epsilon>0$, then \eqref{eq:fidelity} gives squared fidelity at most $q^{-m\epsilon}$ for the entire output, even under trace-preserving SEP.

For budgets in qubit Bell pairs the asymptotic rate is divided by $\log_2 q$. For the upper bound in \eqref{eq:partition}, replace $q^M$ by the product of the crossing pair dimensions. For achievability an edge with $b$ qubit pairs can supply $\lfloor b/\log_2 q\rfloor$ copies of $\Phi_q$ by locally preparing the pairs and teleporting one side in a single encoded register. This loses less than one $q$-level pair per edge. The finite cost and the sharp saving in Theorem~\ref{thm:cost} use whole $\Phi_q$ units throughout.

\topic{Scope}
On a fixed tree, the edge-cut characterization of \cite[Theorem~5]{YSM} gives a cost linear in $n$ here because every Schmidt rank is a power of $q$. The triangle protocol exploits a cycle. Other distribution protocols study gate counts and computational efficiency \cite{CKL}. Our objective counts only the initial pairs. The proof relies on recovery of both labels from any two leaves and on the group law in \eqref{eq:phase}. It does not establish that partition tests suffice for other targets or that the fidelity bound is optimal below threshold.

\topic{Checks and assistance}
The companion files \texttt{verify.py} and \texttt{verification.json} check all $7^6=117{,}649$ stocks with entries from zero through six, enumerate minimal supplies at degrees one and two, compare the cost formula with direct pricing of these blocks for all $4^6$ price vectors in $\{0,1,2,3\}^6$, and test \eqref{eq:phase} for cyclic groups of orders $2,3,4$ and the products $\mathbb Z_2^2,\mathbb Z_2\times\mathbb Z_3$. The proofs do not rely on these checks. OpenAI ChatGPT and Codex assisted with mathematical derivations, computational checks and manuscript preparation.

\end{document}